\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[hmargin=26mm,vmargin=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{154861}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\usepackage{bookmark}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}

\newtheorem{prop}[thm]{Proposition}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\T}{\mathbb T}

\newcommand{\dif}{\,d}
\newcommand{\dx}{\,dx}

\newcommand{\ind}{\mathbf 1}

\newcommand{\sgn}{\operatorname{sgn}}

\numberwithin{equation}{section}
\newcommand{\cf}{\mathrm{c}}
\newcommand{\Wien}{\mathrm{A}}
\newcommand{\op}{\mathrm{op}}

\newcommand{\suppf}{\mathrm{spec}}
\newcommand{\Lop}{\mathcal L}
\newcommand{\Bop}{\mathcal B}
\newcommand{\Aop}{\mathcal N}
\newcommand{\midd}{\mathcal I}

\hypersetup{pdftitle={A sharp half-window for aperiodic autocorrelations with prescribed ends}}
\title{\vspace{-8mm}A sharp half-window for aperiodic\\ autocorrelations with prescribed ends}
\author{\normalsize Sponsored by \textbf{Axel Hu}\\[2pt]
\small Research, writing and Lean formalization by OpenAI Codex}
\date{}
\hypersetup{pdfauthor={Axel Hu (sponsor), OpenAI Codex (research and writing)}}
\begin{document}
\maketitle
\begin{abstract}
In a real sequence of length $n+1$ and amplitude at most one, one can
prescribe arbitrary values in $[-1,1]$ for the unnormalized aperiodic
autocorrelations at lags $1$ through $\lfloor n/2\rfloor+b_n$, for any
preassigned nonnegative integer sequence $b_n=o(n)$. The zero-lag
energy can be fixed at $(1-o(1))n$ independently of these values.
One may also prescribe any fixed number of entries at each end. All subsequent correlations differ
uniformly by $o(1)$ from the contributions of these ends. The proportion
$1/2$ is sharp. We prove a two-factor product theorem that includes this
result. An angular construction with two orientations gives a uniformly
invertible normal equation through the half-window. A localized square
excludes concentration at the change of orientation. A second theorem
uses a common first factor and an affine second factor on an entire
ellipsoid of targets, at a shorter proportional width.
\end{abstract}

\begingroup
\small\setcounter{tocdepth}{1}
\tableofcontents
\endgroup
\clearpage

\section{Statements}

For a real vector $g=(g_0,\ldots,g_n)$ write
\[
 C_k(g)=\sum_{j=0}^{n-k}g_{j+k}g_j,\qquad 0\le k\le n .
\]
All coefficient and lag bounds below are in absolute units, with no
division by the length or the energy. A vector is admissible if every
entry lies in $[-1,1]$. The same convention applies to its polynomial
$G(z)=\sum_{j=0}^n g_j z^j$, allowing zero entries at either end.
An end of length $H$ is read from the outside in. For two admissible
ends $U=(u_j)_{0\le j<H}$ and $C=(c_j)_{0\le j<H}$ put
\[
 d_k=\sum_{\substack{0\le i,j<H\\i+j=n-k}}u_i c_j.
\]
We always take $H$ fixed and $n$ large.

\begin{thm}[Aperiodic correlations]\label{t:ac}
Let $0\le w=w_n\le n$ be integers. For every $H\ge1$ the following
property holds if and only if $\limsup w_n/n\le1/2$.

There exist numbers $0<\gamma_n<1$ tending to one and
$\varepsilon_n\to0$ such that for all sufficiently large $n$,
all admissible ends $U,C$ and every list $r_0,\ldots,r_w$ in $[-1,1]$,
there is an admissible vector with those ends satisfying
\begin{align}
 C_0(g)&=\gamma_n^2 n + r_0,\label{eq:ac}\\
 C_k(g)&=r_k &&(1\le k\le w),\notag\\
 |C_k(g)-d_k|&\le\varepsilon_n &&(w<k\le n).\notag
\end{align}
\end{thm}

Indeed necessity follows by prescribing $-1$ at every positive
lag up to $w$. Since $\sum_{k>w}|d_k|\le H^2$, evaluation at one gives
\[
 0\le\Big(\sum g_j\Big)^2
 \le n+1-2w+2H^2+2(n-w)\varepsilon_n .
\]
More precisely, with zero ends and $r_0=-1$ the same argument gives
\[
   2w+1-\gamma_n^2 n\le 2(n-w)\varepsilon_n.
\]
Thus a prescribed excess over the half-window constrains how
quickly the exterior error can decay.
For the other direction, we will prove a stronger assertion.
For example, take $H=1$ and $g_0=g_n=1$. These choices force
$C_n=1$, and every lag strictly between the prescribed window and the
last one can still be made uniformly $o(1)$.

On $\T=\R/\Z$ put $e(x)=\exp(2\pi i x)$, $z=e(x)$ and $Z=z^n$.
A star on a Laurent polynomial with real coefficients means
$A^*=A(z^{-1})=\overline A$. Write $\Pi_I$ for Fourier projection
to a set $I\subset\Z$, identifying real intervals with their integer
points when used as subscripts. In addition to normalized $L^p$ norms
we use
\[
 \|f\|_{\cf}=\sup_{j\in\Z}|\widehat f(j)|,\qquad
 \|f\|_{\Wien}=\sum_{j\in\Z}|\widehat f(j)|.
\]
Identify fixed vectors with their polynomials. We prescribe the low
ends of $G,P$ as $U,V$ and their reversed high ends as $C,D$,
respectively. Put
\begin{equation}\label{eq:ends}
 E=UV+Z^2 C^*D^*,\qquad Q=[-w,w],\qquad \midd=[H,n-H].
\end{equation}

\begin{thm}[Two adjustable factors]\label{t:joint}
Let $w=\lfloor n/2\rfloor+b_n$ with $b_n$ any preassigned nonnegative
integer sequence satisfying $b_n=o(n)$. For each fixed $H$ there are
$0<\gamma_n<1$ tending to one such that, for all sufficiently
large $n$, for every choice of four
admissible ends and every real Laurent polynomial $R$ supported in $Q$
with $\|R\|_{\cf}\le1$, one can find admissible $G,P$ of length $n+1$
with these ends and
\begin{equation}\label{eq:joint}
 GP=E+Z(\gamma_n^2 n+R)+\mathcal E,\qquad
 \Pi_{n+Q}\mathcal E=0,\qquad \|\mathcal E\|_{\cf}=o(1).
\end{equation}
The error tends to zero uniformly in the data. If $V=C$, $D=U$ and
$R^*=R$, one may take $P=Z G^*$.
\end{thm}

The symmetric case gives sufficiency in Theorem~\ref{t:ac} by taking
$b_n=\max(0,w_n-\lfloor n/2\rfloor)$ and filling any unrequested
intermediate entries with zeros. Taking $H=1$, the first entries
of both inputs equal to one and their last entries equal to zero gives
a bounded real convolution beginning with one, peaking at $(1-o(1))n$
and vanishing exactly at every other position of the central window
when $R=0$. In fact every coefficient except those at zero and $n$
is then $o(1)$. Thus even under a bound of one on every earlier
coefficient the first large real product coefficient can approach
the trivial upper bound $n+1$ in relative terms. No consequence
requiring the alphabet $\{-1,0,1\}$ follows by rounding.

\begin{thm}[One first factor]\label{t:single}
Fix nonzero admissible templates $A_0,B_0$ of length $m$. Fix
$0<\gamma<1$ and $0<\tau<(1-\gamma^2)/2$, and put $w=\lfloor\tau n\rfloor$.
Consider any finite family of real Laurent polynomials $R_j$ supported
in $Q$, with the family and its size allowed to vary with $n$, satisfying
\begin{equation}\label{eq:size}
 M_n=\bigg(\sum_j\|R_j\|_2^2\bigg)^{1/2}=o(n^{3/4}).
\end{equation}
For all sufficiently large $n$ and any four admissible ends
there are a single admissible $G$ and an
affine map $R\mapsto P_R$ on the real coefficient space of $Q$ such that
for every $R=\sum_j u_jR_j$ with $\sum_j u_j^2\le1$, the two polynomials
have the prescribed ends, $P_R$ is admissible, and
\begin{equation}\label{eq:single}
 G P_R=E+Z\big(\gamma^2(n/m) A_0 B_0^*+R\big)+\mathcal E_R,
 \quad\Pi_{n+Q}\mathcal E_R=0,\quad
 \sup_R\|\mathcal E_R\|_{\cf}=o(1).
\end{equation}
For $w=o(n)$ the same assertion holds with a suitable $\gamma_n\to1$
in place of $\gamma$. In this case one can also require $w\ge m-1$
by enlarging the window.
\end{thm}

For example, one first factor suffices for the entire Euclidean unit
ball of mixtures of $o(\sqrt n)$ arbitrary lists with entries bounded
by one and width proportional to $n$. The input to the affine map is
the resulting list, so linear dependencies among the lists are harmless.
In Theorem~\ref{t:joint} the two inputs can depend jointly and
nonlinearly on the list. The obstruction at one half concerns the
symmetric version with arbitrary data.

\subsection{Background and strategy}
The prescription of a whole impulsive autocorrelation goes back to
Huffman \cite{Huffman}. See \cite{Wang} for constructions addressing
peak-to-average power, and the companion manuscript \cite{Peak}
for real amplitudes with exactly vanishing intermediate lags.
An exact impulse construction by choosing reciprocal roots gives little
direct freedom at fixed ends. Here we use the allowed error away from
a designated window. The energy can approach the largest possible
energy $n+1$ to relative error $o(1)$ while a proportional number of
unnormalized correlations take independently prescribed values.

We use the auxiliary trigonometric polynomials, interval packing and
stationary phase construction of \cite{Ultra}, before the step to real
signs. The extra choices are important. First we subdivide the packed
arcs simultaneously and construct reciprocal analytic functions whose
moduli are small on complementary families of arcs. They let us put
in all four ends without introducing large extraneous coefficients.
A family of speeds gives the simultaneous statement
\eqref{eq:single} by a Gram estimate. We give its proof first.

For the longer window we add a small exterior polynomial to ensure
strict positivity of the real part on the circle. Its higher frequencies
are confined, up to small errors, to two angular regions where there is
room for them. We factor the target into positive and negative
frequencies and interchange their roles as the speed crosses $1/2$.
The inverse problem is most delicate right at these crossings. We show
that a hypothetical lost direction would have a nonzero local limit
whose square vanishes. The last step is an exact correction. It has
to preserve two types of smallness, one for coefficients far from the
center and one for functions concentrated near moving angular points.

All estimates involving auxiliary parameters below are uniform in the
four admissible ends. Constants in an $o(1)$ can depend on fixed
auxiliary choices. We first work to an arbitrarily small fixed exterior
budget, with a strict input margin, and finally take a diagonal sequence
of budgets. The same convention applies to the margins in this paper.

\section{A packing with two colors}\label{s:packing}

\subsection{Trigonometric data}
For any small $\delta>0$ we use a finite symmetric list of nonzero
frequencies $\alpha\in\Z^d$, pairwise nonparallel up to sign,
with at least two sign pairs. There are a vector $\mathbf v\in\R^d$
and a real trigonometric polynomial
\begin{equation}\label{eq:aux}
 U_*(y)=\sum_\alpha c_\alpha e(\alpha\cdot y),\quad
 \|U_*\|_\infty\le1+C\delta,\quad
 \lambda_\alpha=\alpha\cdot\mathbf v,\quad
 |c_\alpha|^2=w_\alpha=|\lambda_\alpha|>0 .
\end{equation}
The sum of the weights can be set to $1-\eta$ for arbitrarily small
$\eta>0$ \emph{after} the frequency list is fixed.

Here is the precise adjustment to \cite[Proposition 4.1]{Ultra},
also used in \cite[Section 8]{Peak}. Take the initial polynomial of that
proof with squared norm at least $1-\delta$ and nonzero coefficients
$b_s$. For the later volume, lattice count and vector normalization
steps in (4.5), (4.7), (4.8) of \cite{Ultra}, use a tolerance
$\rho$ so small that $\rho(1+\sum_s|b_s|)\le\delta$.
The spreading lemma there allows the approximation errors to be chosen
so the product of the suprema of the factors over any one $s$ is at
most two and the total supremum error is at most $\delta$. The $n_s$
frequencies over $s$ have a common coefficient modulus
$|b_s|/\sqrt{n_s}$ and a common weight satisfying
\[
 \frac{(1-\rho)^2}{(1+\rho)^3}
 \le\frac{n_s w_\alpha}{|b_s|^2}\le\frac1{1+\rho}.
\]
Multiplying that whole box by $\sqrt{n_s w_\alpha}/|b_s|$ costs
$O(\rho |b_s|)$ in supremum norm and respects conjugation. The weights
now sum to $1-O(\delta)$, so a common scaling of the vector and the
corresponding square-root scaling of the coefficients suffice.

By \cite[Lemma 5.2]{Ultra} there are $J_0\ge1$ and
$\theta_j\in\T^d$ giving disjoint closed arcs
\begin{equation}\label{eq:pack}
 x=x_{\alpha j}^*-\lambda_\alpha(t-1/2)/J_0,\qquad
 x_{\alpha j}^*=-\alpha\cdot\theta_j,\quad 0\le t\le1 .
\end{equation}
Opposite frequencies give reflected arcs at the same parameter $t$.
We will impose complementary analytic bounds on two halves of a finer
version of this packing.

\subsection{Reciprocal analytic functions}
Fix $K>1$, a small tolerance $\rho_0>0$, an integer $H$ and a finite
exceptional set of angles invariant under reflection. We can replace
$J_0$ in \eqref{eq:pack} by an even $J$, retaining all but an
$O(\eta)$ proportion of the indices, called active, with the same
number in each half. We need disjoint interiors only, and the new
closed active arcs avoid the exceptional set. There is a smooth
nonvanishing function $L$ on the circle such that $L$ and $L^{-1}$
are analytic in the disk, have real Taylor coefficients, constant
one, and
\begin{align}
 &\widehat{L^{\pm1}}(k)=0\quad(1\le k<H),\qquad
   \sup_{k\ge1}|\widehat{L^{\pm1}}(k)|\le\rho_0,\qquad
   \|L^{\pm1}\|_\infty\le 2e^K,\label{eq:L}\\
 & |L^{-1}|\le2e^{-K}\quad(j\le J/2),\qquad
   |L|\le2e^{-K}\quad(j>J/2)\label{eq:colors}
\end{align}
on all active arcs of the indicated indices. Only fixed $K$ is needed
when choosing $\eta$.

To see this take a smooth real periodic $f$ with $f(t+1/2)=-f(t)$
and $|f|\le K$, equal to the two constants $K,-K$ on intervals of
length at least $1/2-\eta$ each. Let $b$ be a smooth cutoff supported
in $(0,1)$, equal to one on $[\eta,1-\eta]$, with $0\le b\le1$.
On every arc in \eqref{eq:pack} put
\[
 g(x)=b(t) f(M p(t)),\qquad p(t)=(3t+t^2)/4 ,
\]
where $M$ is a large integer, and extend by zero. This gives a real
even smooth function. Set $T=2\Pi_{>0}g$. The real part of $T$ is
$g-\int g$, with $\int g=O(M^{-1})$. Write
$\epsilon=\sgn(dt/dx)$ on an arc and
$f_\epsilon=2\sum_{\epsilon l>0}\widehat f(l)e(l\,\cdot\,)$.
On that arc we have, uniformly,
\begin{equation}\label{eq:analytic}
 T(x)=b(t)f_\epsilon(Mp(t))+O(M^{-1}),
\end{equation}
and the main term off all arcs is zero. Indeed, a nonzero $l$ in
the expansion of $f$ produces an angular phase with derivative of
sign $\epsilon\,\sgn(l)$ and size comparable to $M|l|$.
At Fourier frequencies $k$ of the opposite sign or zero, two
integrations by parts give a bound $O((M|l|+|k|)^{-2})$ for the
term before multiplication by $\widehat f(l)$. Sum these bounds
over $k,l$, on the fixed finite family of arcs.

For either sign, $\exp(\pm b(t) f_\epsilon(y))-1$ is smooth, compactly
supported in $t$, and has zero mean in $y$ since only strictly
one-sided frequencies occur. Its Fourier expansion in $y$ has summable
$C^1_t$ norms. Substituting $y=Mp(t)$ gives a bound $O(M^{-1/2})$
on every angular coefficient by the second derivative test, including
any angular modulation since $x$ is affine in $t$. Equation
\eqref{eq:analytic} thus gives
$\|\exp(\pm T)-1\|_{\cf}=O(M^{-1/2})$. The same bound holds
for $\widehat T(k)$ by the expansion of $g$. Set
\[
 L=\exp\big(T-\Pi_{[1,H-1]}T\big).
\]
Deleting those fixed terms costs $o(1)$ in supremum norm in either
exponential, and gives the exact Taylor conditions.

For both signs, $g=\pm K$ on a union of parameter intervals of total
length at least $1/2-O(\eta)-O(1/M)$. This follows by changing
variables by $p$ and summing complete periods with the smooth
Jacobian. Subdivide $[0,1]$ into $Q_0$ equal intervals, using
$Q_0$ even and sufficiently large after choosing $M$. For each original
$j$ keep subintervals lying entirely in a constant region, deleting
an entire subinterval for all frequencies if any of its closed
subarcs meets an exceptional angle. We can keep the same number of
each color, at least $(1/2-O(\eta))Q_0$. The subarcs still have
the required centers because for a midpoint $t_0$ the new vector is
\[
 \theta_j+\mathbf v(t_0-1/2)/J_0 .
\]
Take $J=J_0Q_0$, place the $+K$ indices in the first half and the
$-K$ indices in the second, leaving unused places inactive.
This proves \eqref{eq:L}--\eqref{eq:colors}. In particular every
frequency in an active group receives the same color without any
independence assumption on the packed arcs.

\section{A family of carriers}\label{s:carrier}

Take $0<\gamma<1$ fixed. When proving Theorem~\ref{t:single}
choose a closed interval of positive length
$[s_-,s_+]\subset(\gamma^2,1-2\tau)$. For Theorem~\ref{t:joint}
use such an interval in $(\max(\gamma^2,.95),1)$.
The parameter $s$ runs through this interval. We first work in one
angular variable, at length parameter $\nu$. In the two-factor result
$\nu=n$. For the templates in Theorem~\ref{t:single} we will use
$\nu=\lfloor n/m\rfloor$ and evaluate the carrier at $z^m$.

\subsection{Main arcs}
Take $d_*=1-4a$ with $a>0$ small enough that $s_-d_*>\gamma^2$.
On each active index choose a closed interval $J_j$ strictly inside
$((j-1)/J,j/J)$, symmetric about $y_j=(j-1/2)/J$.
Take smooth $\chi_j$ symmetric on $J_j$, between $\sigma>0$ and $1$,
equal to $\sigma$ on short end intervals and with
$\int_{J_j}\chi_j^2\ge(1-\eta)/J$. The transition and end intervals
can be chosen short enough for any $\sigma$. Put $Q_j''=\chi_j^2$,
$Q_j'(y_j)=0$. Use the disjoint arcs
\begin{equation}\label{eq:mainarc}
 x=x_{\alpha j}^*-\lambda_\alpha Q_j'(y),\qquad y\in J_j.
\end{equation}
The gaps have total length $O(\eta)$. Use representatives
$x_{\alpha j}^*$ in $(-1/2,1/2)$ opposite in sign for opposite
frequencies. The packing with reflection and the strict trimming
keep the arcs away from the two fixed points of reflection.

For $j\le J/2$ put $a_j=a$ and otherwise $a_j=3a$.
The unscaled speed is $v=a_j+d_* y$. Its lower group is below
$1/2-a$, its upper group above $1/2+a$. Let
\[
 v_s=\tfrac12+s(v-\tfrac12),\qquad a_{js}=(1-s)/2+sa_j .
\]
On \eqref{eq:mainarc} define
\begin{align}
 \phi_{\alpha js}(x)
 &=a_{js}(x-x_{\alpha j}^*)+
 s d_*\big((x-x_{\alpha j}^*)y+\lambda_\alpha Q_j(y)\big),
 \label{eq:phase}\\
 W_s(x)&=\frac{c_\alpha}{\sqrt{w_\alpha}}\,
 e\big(\sgn(\lambda_\alpha)/8+\nu\phi_{\alpha js}(x)\big).\notag
\end{align}
The phase derivative is $v_s$ and the second derivative is
$-s d_*/(\lambda_\alpha\chi_j^2)$. The use of the displacement
in the first term of \eqref{eq:phase} matters for nonintegral
$\nu a_{js}$.

For clarity we give the coefficient estimate used below. Insert a
smooth cutoff $g_j(y)$ between zero and one supported in the interior
of $J_j$, equal to one except in the two short end intervals, monotone
on each end. With a smooth amplitude $b(x)$ the contribution of the
arc to $\sqrt\nu\,\widehat{bW_s}(k)$ with this cutoff is
\begin{equation}\label{eq:sp}
 \frac{g_j(y)\chi_j(y)}{\sqrt{s d_*}}\,
 b(x)c_\alpha\,e\big(-k x_{\alpha j}^*+
          \nu s d_*\lambda_\alpha Q_j(y)\big)+o(1),
 \qquad y=\frac{k/\nu-a_{js}}{s d_*}.
\end{equation}
It is interpreted as zero to leading order outside $J_j$.
This is one-dimensional stationary phase with an interior cutoff
as in \cite[Lemma 2.2]{Ultra}. The curvature cancels the signed
eighth turn. The error is uniform on compact ranges of $k/\nu$
by nondegeneracy and compactness of the amplitude family in smooth
norms. Large $|k/\nu|$ uses the first derivative bound. For any $k$
at most one $j$ contributes a main term. At $b=1$ the sum is
\[
 \frac{g_j(y)\chi_j(y)}{\sqrt{s d_*}}\,
 U_*(k\theta_j+\nu s d_*\mathbf v Q_j(y)),
\]
where $\theta_j$ now refers to the refined center. With $|b|\le B$
on the main arcs, a bound available without phase matching is
$B\sum_\alpha\sqrt{w_\alpha}/\sqrt{s_-d_*}+o(1)$.

\subsection{Gaps and crossings}\label{s:gaps}
We complete $v$ on $[0,1/2]$ and reflect evenly. Write $l_i$ for
the lengths of the gaps on this half, including its end gaps, and
$l=\sum_i l_i$. Assign disjoint closed speed intervals inside
$(1/4,1/3)$ of lengths $l_i/(20l)$. In the middle of each gap use
a linear increase across its interval on at least half the gap.
Thus the slope is at least $1/(20l)$. Join the ends to the main
arcs by short steep segments. Start and end the half circle at
speeds strictly between $.15$ and $.22$. Make the choices so that
in fixed neighborhoods of $0$ and $1/2$ the speeds after scaling
are below $.30$ in the two-factor construction. The speeds stay in
a fixed compact subinterval of $(0,1)$.

Here and below the sum of the inverse square roots of the minimum
absolute slopes of all short connecting pieces may be taken as small
as desired. On the main-arc ends where $g_j\ne1$ the corresponding
sum can likewise be made arbitrarily small by taking $\sigma$ small.
One can first reserve a short interval at each end of a gap,
then use fixed intermediate speeds strictly inside $(0,1)$, distinct
from the speeds to be joined. When both ends are on the same side
of $1/2$ the intermediate speeds stay on that side. This allows
arbitrarily steep slopes even for equal endpoint speeds. At each
change of side reserve one monotone crossing as follows.

For the moving crossings take a large parameter $\Lambda$, and on
a fixed short interval centered at $\xi$ set
\begin{equation}\label{eq:crossing}
 v(\xi+t)=\tfrac12\ \pm\big(\kappa t+q_0(\Lambda t)\big).
\end{equation}
Here $\kappa$ is a large fixed number, $q_0$ is smooth odd
nondecreasing, linear with positive slope at and near zero,
constant $b>0$ for arguments $\ge1$, and $b$ is small and fixed.
This gives a lower bound $\kappa$ on absolute slope.
Choose the half-length so that the endpoint deviations from half
are small fixed numbers greater than $b$, for all sufficiently large
$\Lambda$. The center may range over a smaller fixed interval of
positive length while the pieces on the two sides are adjusted by
linear interpolation to the chosen speeds. Use reflected centers
on the negative half. All piece lengths in this description can
be bounded below by fixed positive numbers, except for the internal
scale in \eqref{eq:crossing}. The slopes outside the crossing intervals
are bounded in absolute value above and away from zero. In the
one-factor construction simply keep these centers and $\Lambda$
fixed.

On every gap integrate $\nu v_s$ to define the phase. Join the two
prescribed phases modulo one, using value one for the wave at the
reflection-fixed endpoints. This is done by adding a bounded multiple
of a fixed smooth step within the gap, away from \eqref{eq:crossing},
constant near both ends. It can be arranged in a common part of
the middle segment. Then extend by $W_s(-x)=\overline{W_s(x)}$.
The wave is unimodular, with real Fourier coefficients, continuous
first derivative and finitely many smooth pieces. Bounded phase
adjustments may always be treated as smooth amplitudes. Near each
crossing the phase is an exact translate up to a constant, even
when the center is moved.

\subsection{Bounds on the completed wave}\label{s:wavebounds}
We record the uniformity of the estimates. On any of the monotone
speed pieces with $|v'|\ge c$ the second derivative test bounds the
scaled coefficient by
$O(c^{-1/2})(\|b\|_\infty+\operatorname{Var} b)$. If the amplitude
has a fixed bound on its derivative on the piece, the term involving its variation
can be dropped at the cost of $o(1)$, with an absolute constant
in the remaining bound for $s$ bounded away from zero. In fact
restrict first to $|v_s-k/\nu|\le\nu^{-1/3}$, an interval of
length $O_c(\nu^{-1/3})$. On the rest the first derivative test
gives $O(\nu^{-1/6})$ after scaling, with a constant allowed to
depend on the fixed variation. At a given $k$ at most one pair
of reflected middle segments can contribute more than $o(1)$,
by the disjoint closed speed ranges. The whole scaled gap cost is
therefore
\begin{equation}\label{eq:gapcost}
 O\big((\sqrt\eta+\beta)\|b\|_\infty\big)+o(1),
\end{equation}
where $\beta$ bounds the two sums for the short pieces and main-arc
ends. For the latter we allow the bounded variation monotone
cutoffs in addition. Constants may depend on $s_-$.
These estimates apply also after fixed angular dilations, reflection,
and multiplication by a monomial, with fixed multiplicities.
In particular, by taking $\delta$ small, then $\eta,\beta$ small,
we can make
\begin{equation}\label{eq:margin}
 \gamma\sqrt{\nu}\,\|W_s\|_{\cf}\le1-4\zeta
\end{equation}
for some $\zeta>0$ independent of $\nu$, since
$\gamma/\sqrt{s_-d_*}<1$.

For fixed geometry, at frequencies a fixed normalized distance from
the speeds on the support of a smooth amplitude, the unscaled
coefficient is $O((\nu+|k|)^{-2})$. Integrate twice by parts on
the pieces. Boundary terms from the first integration cancel because
the wave and first derivative match. Terms from the second are of the
stated order. This applies also to a smooth cutoff of a doubled or
reflected phase. Estimates for growing $\Lambda$ are given in
Section~\ref{s:changing}.

We will use a selection argument. At distinct speeds $s,t$ the
correlation between modulations of $W_s$ and $W_t$, each possibly
conjugated, with amplitudes of bounded magnitude and variation, is
\begin{equation}\label{eq:gram}
 O\big((\nu |s-t|)^{-1/2}\big)
\end{equation}
uniformly in the two integral modulations. Indeed the curvature
of the phase difference on each piece, after moving the smooth steps
into the amplitudes, is $\nu(s-t)v'$ or $\pm\nu(s+t)v'$ up to sign.
This argument works for \eqref{eq:crossing} with growing $\Lambda$
at the same centers for the two speeds. It works for a fixed
dilation $z\mapsto z^m$ as well.

\begin{lem}[Selection]\label{l:select}
Take $J'=\lceil\sqrt n\rceil$ equally spaced speeds in the fixed
interval, with $\nu\asymp n$. At each speed allow any collection of
tests $u_{s,k}$ consisting of either orientation, any modulation and
any of a family of multipliers with uniformly bounded magnitude and
variation. With a fixed angular dilation allowed, for any finite list
$f_j$ in $L^2(\T)$,
\begin{equation}\label{eq:select}
 \sum_s\sup_{k,\ \sum |d_j|^2\le1}
 \Big|\Big\langle\sum_j d_j f_j,u_{s,k}\Big\rangle\Big|^2
 \ \lesssim\ \sum_j\|f_j\|_2^2 .
\end{equation}
\end{lem}

\begin{proof}
Use one choice of $k,d$ per speed, with arbitrary variation between
speeds. In the Hilbert sum over $j$ the corresponding test has
components $\bar d_j u_{s,k}$, with the inner product linear in the
first variable. Cauchy--Schwarz in $j$ preserves the bound
\eqref{eq:gram}. The Gram matrix has absolute row sums at most
\[
 C\bigg(1+\sum_{1\le l\le J'}(nl/J')^{-1/2}\bigg)\le C'.
\]
The same bound holds for its operator norm, giving \eqref{eq:select}
by taking suprema. The proof also allows any fixed finite union of
the indicated test families.
\end{proof}

\section{The four ends}\label{s:ends}

For the template result write $W=W_s(z^m)$ and $L=L(z^m)$, suppressing
the dilation in $L$ after this convention.
For the two-factor result $m=1$. Put
\[
 W'=Z\overline W,\qquad T=W/W'=Z^{-1}W^2,\qquad h=\gamma\sqrt{n/m}.
\]
The prime denotes the complementary wave throughout. We will use
two smooth amplitudes $a,b$, both one in the two-factor result.
With a common analytic multiplier $J_*$ of constant one put
\[
 U_0=U L J_*,\quad V_0=V L^{-1}J_*,\quad
 U_1=(C L^{-1}J_*)^*,\quad V_1=(D L J_*)^*.
\]
The notation for the star extends to smooth real-coefficient series.
For the moment take $J_*=1$. Later it will have its first $H-1$
positive coefficients zero and be close to one in $L^2$.

Let $\omega_-,\omega_+$ be disjoint low and high masks with values
in $[0,1]$, equal to one on the corresponding main arcs.
All real-valued masks are even. Ratios in the formulas are needed
only on the support of the masks. Define
\begin{align}
 X&=U_0+ZU_1-T(a/b)(\omega_+ V_0+\omega_- ZV_1),\label{eq:X}\\
 Y&=V_0+ZV_1-\overline T(b/a)(\omega_- U_0+\omega_+ ZU_1).
 \label{eq:Y}
\end{align}
The two identities that motivate these choices are
\begin{align}
 WaY+W'bX
 &=Wa\big((1-\omega_+)V_0+(1-\omega_-)ZV_1\big)\notag\\
 &\quad+W'b\big((1-\omega_-)U_0+(1-\omega_+)ZU_1\big),
 \label{eq:linear}\\
 XY&=UVJ_*^2+Z^2(CDJ_*^2)^*+ZE_1+E_2,\label{eq:quadr}\\
 E_1&=(1+\omega_-^2)U_0V_1+(1+\omega_+^2)U_1V_0,\notag\\
 E_2&=-T(a/b)(\omega_+ V_0+\omega_- ZV_1)(V_0+ZV_1)\notag\\
    &\quad-\overline T(b/a)(\omega_- U_0+\omega_+ ZU_1)(U_0+ZU_1).\notag
\end{align}
In \eqref{eq:linear} the surviving terms on each main arc are small
by \eqref{eq:colors}. Specifically, on the lower arcs they contain
$V_0$ or $U_1$ and on the upper arcs $U_0$ or $V_1$.

We explain the order of choices for a fixed coefficient budget
$\varepsilon>0$. Assume $a,b,J_*$ have fixed supremum bounds independent
of $K,\eta,\beta$. First ensure a strict margin as in
\eqref{eq:margin}, leaving room in the choice of $\eta,\beta$.
After fixing the frequencies in \eqref{eq:aux}, take $K$ sufficiently
large that
\[
 C e^{-K}\sum_\alpha\sqrt{w_\alpha}\le\varepsilon .
\]
The weights here may still be commonly scaled by a bounded factor.
Choose $\eta$ so small that $Ce^K\sqrt\eta\le\varepsilon$.
Then complete the arc and color choices and take $\beta$ sufficiently
small. The constants $C$ here need only account for the fixed templates,
number of lifts, ends, supremum bounds and speed interval. For a
multiplier on $z^m$, apply \eqref{eq:sp} after dividing the circle
into $m$ lifts. The linear term in the phase may have nonintegral
slope $k/m$ on a lift, but the estimate with absolute values applies
unchanged. Thus \eqref{eq:sp} and \eqref{eq:gapcost} give
\begin{equation}\label{eq:historycf}
 \|h(WaY+W'bX)\|_{\cf}\le C\varepsilon+o(1).
\end{equation}
Here $C$ can be absolute by building the fixed costs into the choices.
In every use of \eqref{eq:quadr} we have $\|E_2\|_{\cf}=O(n^{-1/2})$
by the second derivative test on each piece, and $\|E_2\|_2=O(1)$.
The constants in these two bounds can depend on all the fixed
parameters, including bounds for the ratios on the mask supports.

\section{A common factor for an ellipsoid}\label{s:ellipsoid}

We prove Theorem~\ref{t:single}. Keep the geometry fixed.
For every carrier, including the reflected one, all leading speeds
after passage to $z^m$ in units of $n$ lie in
$[\tau+c,1-\tau-c]$ for some $c>0$. This follows from
$s_+<1-2\tau$, since the factor $m\nu/n$ differs from one by $O(1/n)$.
The main waves $h W A_0$ and $h W' B_0^*$ have coefficients of
modulus at most $1-3\zeta$ for large $n$ by \eqref{eq:margin}.
Indeed each template term uses its own residue class modulo $m$.

\subsection{An invertible amplitude}
Avoid the images under $z\mapsto z^m$ of all unit-circle zeros
of the two templates in the colored packing. Replace every factor
$1-\bar\xi z$ of $A_0$ with $|\xi|=1$ by
$1-(1-\lambda)\bar\xi z$, in conjugate pairs where necessary,
to obtain $a$, and set $b=A_0 B_0^*/a$. These amplitudes have real
Fourier coefficients and are smooth for $\lambda>0$ small.
They have fixed supremum bounds, since each ratio of old to new
modulus is at most $(1-\lambda)^{-1/2}$. On the main arcs they converge
uniformly to $A_0,B_0^*$ as $\lambda\downarrow0$. Choose $\lambda$
sufficiently small \emph{after} the main arcs are fixed. Applying
\eqref{eq:sp} in absolute value to the differences on those arcs,
and \eqref{eq:gapcost} with the uniform bounds on the gaps, gives
\[
 \|hWa\|_{\cf},\ \|hW'b\|_{\cf}\le 1-2\zeta
\]
for large $n$. Here and below $\varepsilon$ in the proof of this theorem can be
chosen small compared with $\zeta$, as can the gap costs. This step permits arbitrary common circle zeros of the
templates.

Use $J_*=1$ and smooth masks supported on small neighborhoods of the
main arcs, avoiding all the zeros of $a,b$. On these supports
$2v_s-1$ has the indicated sign and is bounded away from zero.
The four terms with $T$ or $\overline T$ in \eqref{eq:X}, \eqref{eq:Y}
have speeds bounded away from both zero and one, after their displayed
translations. Their coefficient norms are $O(n^{-1/2})$. The analytic
and reflected analytic terms have the exact prescribed entries at
their respective ends by \eqref{eq:L}, and all other individual
coefficients are bounded by $H\rho_0$. Take $\rho_0$ small compared
with $\zeta/H$.

Set $\widetilde G=hWa+X$, $\widetilde P=hW'b+Y$, and let $G_s,P_s$
be their projections to $\midd$ plus the four prescribed ends.
Uniformly in $s$,
\begin{align}
 \|G_s-\widetilde G\|_2+\|P_s-\widetilde P\|_2&=O(n^{-1}),\notag\\
 \|G_s-\widetilde G\|_\infty+\|P_s-\widetilde P\|_\infty
 &=O(n^{-1/2}).\label{eq:fixedcut}
\end{align}
Indeed the scaled waves have unscaled Fourier tails bounded by
$O((n+|k|)^{-2})$ before multiplication by $h$, and the analytic
terms from the opposite end decay to arbitrary order. Both rows
are admissible with margin at least $\zeta$ on $\midd$.
Write $M_s=Z^{-1}(G_sP_s-E)-h^2 A_0 B_0^*$. Then
\begin{equation}\label{eq:base}
 \|\Pi_Q M_s\|_2=O(1),\qquad
 \|(1-\Pi_Q) M_s\|_{\cf}\le C\varepsilon+o(1).
\end{equation}
The main product is exact. Cross terms in \eqref{eq:linear} are
nonstationary on $n+Q$, including the terms with the extra $Z$,
and have the bound \eqref{eq:historycf} elsewhere. In
\eqref{eq:quadr} the smooth $E_1$ has vanishing tails beyond $Q$
since $\tau>0$. The cut costs $O(n^{-1/2})$ in product $L^2$ by
\eqref{eq:fixedcut}.

\subsection{Selecting the right inverse}
On real Laurent polynomials supported in $Q$ put
\[
 T_s^0 r=\Pi_{\midd}\frac{W' r}{ha},\qquad
 D_s r=\Pi_Q\big(Z^{-1}G_s T_s^0r\big).
\]
In $T_s^0$ the discarded $L^2$ norm is $O(n^{-3/2}\|r\|_2)$,
since $W'/a$ has coefficient $\ell^1$ norm $O(1/n)$ outside
$[(\tau+c/2)n,(1-\tau-c/2)n]$. This follows by the fixed
nonstationary bound and convolution. Thus
\begin{align}
 \|T_s^0 r\|_2&\lesssim n^{-1/2}\|r\|_2,\notag\\
 \|G_s T_s^0r-Z r\|_2&\lesssim n^{-1/2}\|r\|_2,
 \qquad \|D_s-1\|_{\op}\lesssim n^{-1/2}.
 \label{eq:right}
\end{align}
In the second bound use $\|G_s-hWa\|_\infty=O(1)$.

Use Lemma~\ref{l:select} on the full family $R_j$.
Choose one speed at which every coefficient of $W'R/a$
and $XW'R/a$ is $O(n^{-1/4}M_n)$ for every requested mixture.
The second test is allowed since $TW'=W$, and the factors other
than the waves and monomials are uniformly smooth. The same estimates
and \eqref{eq:fixedcut} give
\begin{equation}\label{eq:singlecf}
 \|T_s^0 R\|_{\cf}+\|G_s T_s^0 R-ZR\|_{\cf}
 \lesssim (n^{-3/4}+n^{-1})M_n .
\end{equation}
Indeed the discarded part times $G_s$ has $L^2$ cost
$O(n^{-1}M_n)$, and the replacement of $\widetilde G$ by $G_s$
has the same bound.

Finally take $G=G_s$ and
\[
 P_R=P_s+T_s^0 r,\qquad r=D_s^{-1}(R-\Pi_Q M_s).
\]
This gives exact equality in the window. Since
$\|r-R\|_2\lesssim 1+n^{-1/2}M_n$, using $r$ instead of $R$ in
\eqref{eq:singlecf} costs $O(n^{-1/2}+n^{-1}M_n)$ by
\eqref{eq:right}. The added input coefficients are $o(1)$ and
lie in $\midd$. The final exterior error is at most
$C\varepsilon+o(1)$ uniformly. Take budgets successively tending
to zero and increase the starting length for each. For a prescribed
$w=o(n)$, use fixed $\gamma$ tending to one with fixed positive
$\tau<(1-\gamma^2)/2$ at each stage, extending the lists by zero.
This proves Theorem~\ref{t:single}.

\begin{rem}[The size in the selection step]\label{r:size}
The power $n^{-1/4}$ in this choice of speed cannot in general
be replaced by $o(n^{-1/4})$ for the fixed family just used.
At angle zero $W'$ has value one. Its local phase is a linear
function plus $O(nx^2)$ uniformly, and $a(1)\ne0$ is real.
Let $F_l$ be the nonnegative Fej\'er kernel of integral one,
$l=\lceil C_0\sqrt n\rceil$. At the integer frequency nearest
the derivative of the local phase, the real part of $W'/a$ after
demodulation has constant sign and magnitude bounded below on
$|x|\le c_0/\sqrt n$ for small fixed $c_0$. That frequency belongs
to $\midd$. The integral of $F_l$ outside is $O(1/(C_0 c_0))$
by the elementary sine formula. Thus for $C_0$ sufficiently large
the selected coefficient of $W' F_l/a$ is bounded away from zero
at every speed. The kernel has degree $O(\sqrt n)$ and
$\|F_l\|_2\asymp n^{1/4}$. For the single target
$n^{3/4} F_l/\|F_l\|_2$ the added coefficients in this inverse
cannot all be $o(1)$. This observation concerns this choice of
inverse only.
\end{rem}

\section{Repairing the target beyond the requested window}\label{s:target}

We now prove Theorem~\ref{t:joint}. Throughout the rest of the paper
$m=1$, $h=\gamma\sqrt n$, and $w=\lfloor n/2\rfloor+b_n$.
Fix a small budget $\varepsilon>0$. At the half-window the
normalized target can be close to zero or have negative real part.
The freedom at larger lags will be used first to repair this.

\begin{lem}\label{l:repair}
There is a real symmetric Laurent polynomial $J_1$ supported on
$.54n<|k|<.60n$, with $\|J_1\|_{\cf}\le\varepsilon$, such that
for $\gamma<1$ sufficiently close to one, fixed independently of $R,n$,
\begin{equation}\label{eq:F}
 F=1+h^{-2}(R+J_1),\qquad \Re F\ge c_\varepsilon>0 .
\end{equation}
The assertion holds for all sufficiently large $n$.
\end{lem}

\begin{proof}
Choose a smooth nonnegative nonzero cutoff $\psi\le1$ supported
in $(.54,.60)$. Use
\[
 J_1=\varepsilon'\!\!\sum_{k>0,\ k\ {\rm even}}\psi(k/n)(z^k+z^{-k}).
\]
Let $d_0(x)$ denote distance on the circle to $\{0,1/2\}$.
For small fixed $a_0>0$, if $d_0(x)\le a_0/n$, then $J_1(x)\ge
c\varepsilon' n$. In that region $\Re R\ge-(2w+1)=-n-o(n)$.
Elsewhere
\[
 \Re R\ge-\sum_{|k|\le w}|\cos(2\pi kx)|\ge-(1-c_0)n
\]
with $c_0=c_0(a_0)>0$. To see this, subtract half the sum of
$\sin^2(2\pi kx)$ from $2w+1$ to bound the absolute cosine sum.
For $n d_0(x)$ larger than a sufficiently large constant use the
geometric sum for $e(2kx)$. On the remaining compact range in
$[a_0,\infty)$ use uniform Riemann sums for
$\int_{-1/2}^{1/2}\sin^2(2\pi ty)\dif y$ with $t=n d_0(x)$.
Now take $\varepsilon'\le\varepsilon$ positive and sufficiently
small compared with $c_0$, then $\gamma$ sufficiently close to one.
\end{proof}

\subsection{Factorization and the extra frequencies}
Use $\pi_\pm$ to keep strictly positive or strictly negative
frequencies, respectively, and half the constant in either case.
With the principal branch set
\[
 A=\exp(\pi_+\log F),\qquad B=\exp(\pi_-\log F),\qquad AB=F.
\]
The coefficients are real by reflection. The spectra of $A,A^{-1}$
are nonnegative and those of $B,B^{-1}$ nonpositive. Moreover $A=F/B$
has no frequency above $.60n$ and $B=F/A$ has none below $-.60n$.
If $R^*=R$, then $B=\overline A$.
Uniformly in the list, for $C=A,B,A^{-1},B^{-1}$,
\begin{equation}\label{eq:AB}
 \|C\|_{\Wien}=O(1),\qquad \|C-1\|_2=O(n^{-1/2}),\qquad
 \|C-1\|_{\cf}=O(n^{-1}).
\end{equation}
Indeed $\|F-1\|_2=O(n^{-1/2})$ and $\|F'\|_2=O(\sqrt n)$,
where the prime here denotes differentiation in $x$.
The same bounds hold for $\log F$ and its derivative by
\eqref{eq:F}. Cauchy--Schwarz separately below and above frequency
modulus $n$ gives $\|\log F\|_{\Wien}=O(1)$.
Also $\|\log F-(F-1)\|_1=O(1/n)$ by Taylor's formula on the
segment from one to $F$. This gives the coefficient bound on
$\log F$. The exponential series gives all of \eqref{eq:AB}.

Fix a smooth $\beta(t)$ zero for $t\le.45$ and one for $t\ge.49$.
With $J_{1,+}$ the positive part, define
\[
 \widehat{A_f}(k)=\beta(k/n)\big(\widehat{J_{1,+}/(h^2 B)}\big)(k),
 \qquad A_c=A-A_f .
\]
Then $A_c$ is supported in $[0,w]$ and $A_f$ in $[.45n,.60n]$.
For $k>w$ the only possible contribution to $A=F/B$ comes from
$J_{1,+}/(h^2 B)$, which gives the support assertion for $A_c$. For every fixed
integer $j\ge0$,
\begin{equation}\label{eq:far}
 \|\Delta_2^j\widehat{A_f}\|_\infty\lesssim_j n^{-1-j},\qquad
 |A_f(x)|\lesssim_j(1+n d_0(x))^{-j},
\end{equation}
where $\Delta_2$ is a difference with step two. The first bound
follows from the same differences of $\widehat{J_{1,+}}/h^2$,
the Wiener bound for $1/B$, and the discrete product rule for
$\beta$. For the second multiply by $(1-z^2)^j$ and sum.
Define $B_f,B_c$ by reflection with $A,B$ exchanged. The higher
frequencies in the repair are thus concentrated near the two points
reserved in Section~\ref{s:gaps}.

\section{Estimates at a moving crossing}\label{s:changing}

Choose $N$ and $\Lambda$ so that
\begin{equation}\label{eq:scales}
 n^{3/4}\le N=o(n),\qquad b_n=o(N),\qquad
 \Lambda=N^2/n,\quad \sqrt n\le\Lambda=o(N).
\end{equation}
For instance one can take $N=\max(n^{3/4},\sqrt{n b_n})$.
Thus $\Lambda/n$ need not be bounded by a negative power of $n$.
Use \eqref{eq:crossing} at every crossing in the family for $m=1$.
Take an even smooth mask $\theta$ equal to the high-speed indicator
outside $|x-\xi|\le1/N$ at each crossing, changing between zero and
one there by a fixed smooth profile in $N(x-\xi)$, reflected when
necessary. Its transition set is denoted by $\mathcal T$.
The speeds cross at exactly the same centers for every $s$.

\subsection{Ordinary nonstationary tails}
Use a smooth partition into fixed-size windows around the crossings
and the rest of the circle. Each window is a translate of a fixed
cutoff equal to one on a smaller neighborhood. It lies strictly
inside the interval of \eqref{eq:crossing}. Off those windows the
fixed two-integration estimate of Section~\ref{s:wavebounds} applies,
with uniform constants. On a window, write $t=x-\xi$. Suppose the
frequency is separated from the speeds on the support by a fixed
amount in normalized units. For a smooth fixed-window amplitude
the unscaled Fourier bound after $r\ge2$ integrations is
\begin{equation}\label{eq:ibp}
 C_r\Lambda^{r-1}(n+|k|)^{-r}.
\end{equation}
The same bound holds with the exponent of $\Lambda$ reduced to
$r-2$ when the amplitude has the additional factor $z-e(\xi)$.
Here and below a smooth fixed-window amplitude has uniform derivative
bounds to the orders used. These assertions also hold with a cutoff
removing $|t|\le c/\Lambda$ and transitioning within a fixed multiple
of that radius, when the separation is required only on the remaining
support.

Indeed the reciprocal phase derivative, after multiplication by
$n+|k|$, has derivatives of order $j$ bounded by $O_j(\Lambda^j)$
inside $|t|\lesssim1/\Lambda$, and by $O_j(1)$ elsewhere.
The region with the large derivatives has length $O(1/\Lambda)$.
An extra vanishing factor costs $O(1/\Lambda)$ there or consumes
at least one differentiation. This proves the bounds by the product
rule. For a smooth half-speed mask with derivatives on the scale
$1/N$ one may replace $\Lambda$ by $N$ in \eqref{eq:ibp}.
To check this, separate terms with a differentiated mask. They are
supported in $|t|\lesssim1/N$, and all differentiations cost at most
$O(N)$ there. In particular the $\ell^1$ tail with any fixed
normalized separation is $o(1)$ in all these cases.
The estimates apply with reflected phases and fixed integer multiples
of the phase, with the corresponding changes to speeds.

\subsection{One-sided estimates}
In a crossing window look at $W(1-\theta)$ for positive frequency
shifts. We write $K_k$ for the coefficient after removing a common
unit scalar and $e(-k\xi)$. It depends on the local shape and $s,n,k$
and is independent of $\xi$. This uses a translated window and the
absence of a phase adjustment there. For every fixed $L_0$ and $j$,
\begin{equation}\label{eq:boundary}
 |K_k|\lesssim_{L_0,j} N^{-1}
      (1+|k-n/2|/N)^{-j}\qquad (k\ge n/2-L_0 N).
\end{equation}
The three other estimates are obtained by replacing $W$ by $W'$,
exchanging low and high, or reversing the frequency axis about $n/2$.
In each case the estimate is on the side where the chosen part
of the wave has no stationary point away from the crossing.

To prove \eqref{eq:boundary}, insert a smooth cutoff in $\Lambda t$
supported where $q_0$ is linear, equal to one on a smaller such
interval. In the remaining low region the speed is separated below
$1/2$ by a fixed constant. Use \eqref{eq:ibp}, which is stronger
than required on taking $r\ge j+2$, since $\Lambda/n=(N/n)^2$.
In the linear region use $y=Nt$, reversing its sign if needed so
that the low side is $y<0$. The phase after modulation, up to sign
and an additive constant, is
\[
 c_s y^2/2-\lambda y,\qquad
 c_s=s\big(q_0'(0)+\kappa/\Lambda\big),\qquad
 \lambda=(k-n/2)/N.
\]
Here $c_s$ stays in a compact subinterval of $(0,\infty)$.
The cutoff is supported in $y\le1$ and has uniformly bounded
derivatives on bounded intervals. On dyadic intervals
$-2Y\le y\le-Y$, $Y\ge1$, its $j$th derivatives are $O_j(Y^{-j})$.
For $Y$ sufficiently large compared to $1+L_0$, the derivative has
size $\gtrsim Y+\lambda_+$, where $\lambda_+=\max(\lambda,0)$.
Integration by parts $r$ times after rescaling such a smooth piece
costs $O_r(Y[Y(Y+\lambda_+)]^{-r})$. On bounded intervals use the
trivial estimate for bounded $\lambda$ and integrate by parts when
$\lambda$ is large. This proves the result, including the factor $1/N$
from the change of variables.

We will also need a variant with a smooth cutoff to the low side
vanishing at distances $\le C/N$ from the crossing, and equal to
one there at distances $\ge2C/N$ on that side. For $C$ large and
fixed, the linear part of the bound for $k\ge n/2-o(N)$ becomes
\begin{equation}\label{eq:away}
 O_j\big(N^{-1}(C+(k-n/2)_+/N)^{-j}\big).
\end{equation}
Only pieces with $Y\gtrsim C$ occur, so the constant is independent
of $C$. For each fixed $C$ the transition lies entirely within the
linear region for large $n$.

\subsection{History terms for the longer window}\label{s:hist}
Use \eqref{eq:X}--\eqref{eq:Y} with $a=b=1$,
$\omega_\pm=\ind_{\{\pm(v-1/2)>0\}}$, and
\begin{equation}\label{eq:kill}
 J_*(z)=\prod_\xi\left(
 \frac{1-e(-H\xi)z^H}{1-(1-u)e(-H\xi)z^H}\right)^{12}.
\end{equation}
The product includes each reflected crossing and $u>0$ is sufficiently
small and fixed. This has real coefficients and the Taylor requirements
of Section~\ref{s:ends}. Its supremum tends to at most one as
$u\downarrow0$ since each ratio is bounded by $(1-u)^{-1/2}$.
Also $\|J_*-1\|_2^2=\|J_*\|_2^2-1$ tends to zero uniformly.
Thus $J_*$ may be chosen after the geometry to make the changes to
the analytic terms and end products as small as desired in
coefficient norm. It has uniformly bounded derivatives of every
fixed order for fixed choices. Its order of vanishing at the
crossings controls the hard masks used here.

Let
\[
 X_I=U+Z C^*+\Pi_{\midd}X,\qquad
 Y_I=V+Z D^*+\Pi_{\midd}Y .
\]
Then
\begin{align}
 \|X_I-X\|_2+\|Y_I-Y\|_2 &= O(n^{-3/2}),\notag\\
 \|X_I-X\|_\infty+\|Y_I-Y\|_\infty &= O(n^{-1}),\label{eq:historycut}\\
 \|\Pi_{n+Q} h(WY+W'X)\|_2 &= o(1).\notag
\end{align}
For example $T\omega_+$ has speed $2v_s-1$ on its active side
and $ZT\omega_-$ has speed $2v_s$ on its side. Both are bounded
strictly between zero and one away from the thin crossing region.
The reflected terms have speeds $1-2v_s$ and $2-2v_s$ on their
respective sides. The analytic terms in $X,Y$ have the prescribed
first entries and rapidly decreasing tails. In \eqref{eq:linear}
the unshifted waves occur on the side with speed at most $1/2$
and the shifted waves on the side with speed at least $1/2$
before shifting. These statements have a fixed positive separation
from the relevant boundaries off $|t|\le c/\Lambda$, for any fixed
small $c>0$. For the linear terms use $w/n\to1/2$ here.

For precision, cut off the indicated thin intervals smoothly.
In the remaining region the vanishing at the crossings gives
$O((n+|k|)^{-2})$ by \eqref{eq:ibp} with $r=2$ and by the fixed
piecewise bound. Within the thin intervals the amplitude is
$O(\Lambda^{-12})$. For $|k|\le 4n$ use absolute integration
there, and for $|k|>4n$ use two integrations across the full
pieces with no speed obstruction. The masked amplitudes match at
the crossings through at least two derivatives. These bounds prove
\eqref{eq:historycut}. The term $E_1$ in \eqref{eq:quadr} also has
uniformly bounded first derivative. Its coefficients vanish uniformly
as their indices tend to infinity.

Choose all fixed parameters in the order of Section~\ref{s:ends}
after the repair, taking $\rho_0$ and then $\|J_*-1\|_2$ sufficiently
small. The entries of $X_I,Y_I$ on $\midd$ then have modulus at
most $\zeta$ for large $n$. Indeed only the analytic terms can
contribute more than $O(n^{-1/2})$ there, and for them use
\eqref{eq:L} with the bounded number of prescribed entries and
the small $L^2$ change in \eqref{eq:kill}.

\subsection{The large waves at the input edges}\label{s:maincut}
Use a smooth real multiplier $P_0$ in frequency with symbol $p_0(k/n)$,
symmetric about $n/2$, supported in a compact subinterval of
$(0,n)$ and equal to one on a fixed normalized neighborhood of
all carrier speeds. For an angular position $\xi$ put
\begin{equation}\label{eq:weight}
 \|u\|_{(\xi)}=\|u\|_2+\Lambda\|(z-e(\xi))u\|_2,\qquad
 \|u\|_1\lesssim\Lambda^{-1/2}\|u\|_{(\xi)}.
\end{equation}
The latter bound follows by Cauchy--Schwarz with the reciprocal
of $1+\Lambda|z-e(\xi)|$. We have a decomposition
\begin{equation}\label{eq:wavecut}
 h(P_0-1)W=e_0+\sum_\xi e_\xi,\qquad
 \|e_0\|_2=O(n^{-1}),\quad \|e_0\|_\infty=O(n^{-1/2}),
\end{equation}
where
\begin{equation}\label{eq:wavecutloc}
 \|e_\xi\|_{(\xi)}\lesssim \Lambda/n,\qquad
 \|e_\xi\|_\infty\lesssim \sqrt n\,\Lambda/n .
\end{equation}
Use the partition at the start of this section before cutting the
frequencies. The part away from the crossing windows gives $e_0$
by the ordinary two-integration bound. On a window use
\eqref{eq:ibp} with $r=2$, summing squares or absolute values.
For the weighted term use the extra factor version. Commuting
$z$ through $P_0$ costs a first difference $O(1/n)$ supported
on frequencies still separated from the speeds, where the same
coefficient bound applies. This proves \eqref{eq:wavecutloc}.
Make the same decomposition for $h(P_0-1)W'$ by reflection.
Use reflected windows in pairs in all decompositions. In particular
$\|P_0 W-W\|_\infty=o(1)$, and cutting the large wave has
individual coefficient cost $o(1)$ before normalization by $h$.

\section{A pair with controlled errors}\label{s:pair}

Use the two orientations of the target factors
\[
 U_\theta=(1-\theta)A+\theta B,\qquad
 V_\theta=\theta A+(1-\theta)B .
\]
Write $f=h(A-1)$, $g=h(B-1)$. Each has $L^2$ norm $O(1)$
and coefficient norm $O(1/\sqrt n)$. The uncut perturbations are
\begin{equation}\label{eq:fg}
 g_1=W\big((1-\theta)f+\theta g\big),\qquad
 p_1=W'\big(\theta f+(1-\theta)g\big).
\end{equation}
Set
\begin{equation}\label{eq:pair}
 G=hP_0W+X_I+\Pi_{\midd}g_1,\qquad
 P=hP_0W'+Y_I+\Pi_{\midd}p_1 .
\end{equation}

\subsection{Choice of the centers and the speed}
We make three simultaneous choices using one random experiment.
Choose the centers uniformly in their fixed intervals, pairing the
reflected centers, and the speed uniformly on the grid of
Lemma~\ref{l:select}. All phases can be chosen measurably, for
example by taking the fractional part of the required correction.

First, with probability arbitrarily close to one on choosing the
implied constants large, we have
\begin{equation}\label{eq:layer}
 \int_{\mathcal T}(|f|^2+|g|^2)\lesssim N^{-1},\qquad
 \sup_{\mathcal T}(|f|+|g|)\lesssim \sqrt{n/N}.
\end{equation}
Average the first integral, also taking transition intervals of
twice the size. For the second estimate use a smooth reproducing
kernel of bandwidth $O(n)$, identically one in frequency on $[-n,n]$.
Its absolute value is at most $C_j n(1+n\|x\|_{\T})^{-j}$ by
summation by parts. For $x$ within $1/N$ of the center, the
Cauchy--Schwarz estimate for $|f(x)|^2$ is bounded by a constant
times the integral of $|f|^2$ against
\[
 n\big(1+n(\|\,\cdot-\xi\|_{\T}-1/N)_+\big)^{-2}.
\]
This weight has integral $O(n/N)$. Average over the center and
use the same argument for $g$.

Second, put $\Delta_g=(1-\Pi_{\midd})g_1$ and
$\Delta_p=(1-\Pi_{\midd})p_1$. With probability arbitrarily close
to one, again by fixing large constants, we have
\begin{equation}\label{eq:lost}
 \|\Delta_g\|_2+\|\Delta_p\|_2\lesssim n^{-1/2},\qquad
 \|\Pi_{\{k:\,d(k,\{0,n\})>C N\}}(\Delta_g,\Delta_p)\|_2
 \lesssim C^{-1}n^{-1/2}+o(n^{-1/2})\quad(C\ge1).
\end{equation}
Here $d$ is ordinary distance in frequency. We prove these estimates
for $hW(1-\theta)(A-1)$, giving the other choices explicitly below.
The part from $A_f$ in \eqref{eq:far} is negligible away from
$0,1/2$, using a fixed smooth cutoff. Around those points the speed
is strictly below $.30$, and adding frequencies in $[.45n,.60n]$
stays a fixed distance inside the input interval. Thus the
unscaled lost $L^2$ norm for this part is $O(1/n)$ by the fixed
tail $\ell^1$ estimate and $\|h A_f\|_2=O(1)$.

Write $f_c=h(A_c-1)$, supported in $[0,w]$ with coefficients
$O(n^{-1/2})$. Off the fixed crossing windows there is a fixed
speed separation for all these shifts, again giving loss $O(1/n)$.
In each crossing window the coefficient at $k$ is, up to a
unimodular factor,
\begin{equation}\label{eq:translate}
 \sum_{j=0}^w K_{k-j} e(j\xi)\widehat f_c(j).
\end{equation}
The common factor can depend on the center and the other phases.
Conditional on a speed, integration over the fixed interval for
$\xi$ costs at most a constant times the integral of the squared
modulus of \eqref{eq:translate} over the full circle. For $k>n-H$
use \eqref{eq:boundary}, with $w-n/2=o(N)$. The expected squared
loss at this end, \emph{including} weight $(1+|k-n|/N)^2$ inside
the sum of squares, is at most
\begin{equation}\label{eq:kk}
 \frac{C}{n}\sum_{k>n-H}\sum_{j=0}^w N^{-2}
       \big(1+|k-n|/N+(w-j)/N\big)^{-4}
 \lesssim n^{-1}.
\end{equation}
At $k<H$ the local kernel is separated from all the shifted speeds.
The bound $O(\Lambda(n+|k-j|)^{-2})$ alone would not give the
full estimate with the weight. Use \eqref{eq:ibp} with the mask
scale $N$ and a sufficiently large fixed $r$. For $k-j\le H$ it
gives $O_r(N^{-1}(1+|k-j-n/2|/N)^{-r})$, which has the same
summable majorant with $|k|$ and $j$ in place of $|k-n|$ and $w-j$.
For $W'\theta f$ use the upper endpoint again, since $W'$ has
low speed on the high side of $W$. The two terms containing $g$
reverse both the frequency shifts and the speeds, interchanging
the two endpoints. The extra negative frequencies meet speeds
above $.70$ around $0,1/2$. Markov's inequality applied to the
finite list of weighted sums proves \eqref{eq:lost} for all $C$
at once. In addition
\begin{equation}\label{eq:lostsup}
 \|\Delta_g\|_\infty+\|\Delta_p\|_\infty=o(\sqrt n).
\end{equation}
Indeed up to $|k|\le 4n$ use Cauchy--Schwarz with
\eqref{eq:lost}. Beyond that range the carrier tails with the
mask have $\ell^1$ norm $o(1)$ by \eqref{eq:ibp} and the fixed
piecewise bound. Use $\|f\|_{\Wien}+\|g\|_{\Wien}=O(\sqrt n)$.

Third, conditional on the centers, Lemma~\ref{l:select} gives
with probability tending to one
\begin{equation}\label{eq:tune}
 \|g_1\|_{\cf}+\|p_1\|_{\cf}+
 \|Yg_1\|_{\cf}+\|Xp_1\|_{\cf}=o(1).
\end{equation}
In the last two tests use $W\overline T=W'$ and $W'T=W$.
The multipliers in the tests have bounded total variation uniformly
in the centers and $n$, including the compressed transition in
$\theta$. For instance one may use threshold $n^{-1/8}$ for each
constituent test. This proves that \eqref{eq:layer},
\eqref{eq:lost} and \eqref{eq:tune} can hold simultaneously.
Fix such choices from now on.

\subsection{Accounting for the errors}
The inputs in \eqref{eq:pair} have the correct ends. Their interior
coefficients have modulus at most $1-\zeta$ for large $n$, by
\eqref{eq:margin}, Section~\ref{s:hist}, \eqref{eq:wavecutloc}
and \eqref{eq:tune}. We have
\begin{equation}\label{eq:uniform}
 G/h=W U_\theta+o_{L^\infty}(1),\qquad
 P/h=W' V_\theta+o_{L^\infty}(1).
\end{equation}
This follows from \eqref{eq:historycut},
\eqref{eq:wavecut}--\eqref{eq:wavecutloc} and \eqref{eq:lostsup}.
In particular $G/h,P/h$ are bounded in $L^\infty$ and are $o(1)$
from $W,W'$ in $L^2$ by \eqref{eq:AB}.

For a sequence $v_n$ bounded in $L^2$ we say that its
\emph{remote coefficients vanish} if
\[
 \lim_{R_0\to\infty}\limsup_{n\to\infty}
 \sup_{|k|>R_0}|\widehat v_n(k)|=0 .
\]
This property also holds after adding $o(1)$ in $L^2$.
Define the error with the peak translated to the origin by
\begin{equation}\label{eq:err}
 M=Z^{-1}(GP-E)-h^2-R-J_1 .
\end{equation}
We claim a decomposition
\begin{align}
 M&=M_0+\sum_\xi M_\xi,\qquad
      \|M_\xi\|_{(\xi)}\lesssim\sqrt n\,\Lambda/n,\label{eq:M}\\
 \|\Pi_Q M_0\|_2&=O(1),\qquad
    \text{the remote coefficients of }\Pi_Q M_0\text{ vanish},\notag\\
 \|(1-\Pi_Q) M_0\|_{\cf}&\le C\varepsilon+o(1).\notag
\end{align}
In particular every $M_\xi$ has coefficient norm
$O(\sqrt{\Lambda/n})=o(1)$ by \eqref{eq:weight}.

To verify the claim, first leave all factors uncut, as
$hWU_\theta+X$ and $hW'V_\theta+Y$. The identity
\[
 h^2(U_\theta V_\theta-F)=\theta(1-\theta)(f-g)^2
\]
has right side of $L^2$ norm $O(\sqrt n/N)=o(1)$ by
\eqref{eq:layer}. The terms $Yg_1,Xp_1$ have bounded $L^2$ norm
and vanishing coefficient norm by \eqref{eq:tune}. The history
terms follow from \eqref{eq:linear}--\eqref{eq:historycf},
\eqref{eq:historycut} and \eqref{eq:quadr}. In detail, the end
products changed by $J_*^2-1$ have coefficient cost at most
$\varepsilon$ each by the choice of $u$ in \eqref{eq:kill}.
Their leakage into the translated central window tends to zero
in $L^2$ by the fixed smooth bounds. The centered $E_1$ has
vanishing remote coefficients, and $E_2$ has bounded $L^2$ norm
and vanishing coefficient norm even after translation.

For the cuts, the terms $e_0$ of \eqref{eq:wavecut} and the
history truncations have product cost $o(1)$ in $L^2$. The losses
$\Delta_g,\Delta_p$ of \eqref{eq:lost} times the other input
have bounded $L^2$ norm, since the latter is $O(\sqrt n)$ in
supremum norm. They have coefficient norm $o(1)$ as well.
On $O(C N)$ indices at the two ends use the uniform single
coefficient bound for the other input to get $O(\sqrt{C N/n})$,
then use Cauchy--Schwarz on the rest to get $O(1/C)+o(1)$.
Send $C$ to infinity after $n$. All intermediate factors used here
have the two stated bounds, by the same estimates.
Finally place every term with a localized $e_\xi$ from
\eqref{eq:wavecutloc} into $M_\xi$, assigning a double loss once.
The other factor costs $O(\sqrt n)$ in supremum norm, which proves
\eqref{eq:M}. Equivalently, one can first omit all localized losses
from \eqref{eq:pair} to define $M_0$, then telescope the product.
This convention ensures $M_0$ and the sum of the other terms both
inherit the real and, when present, reflection symmetries.

\section{A uniform lower bound for the adjoint}\label{s:lower}

Work in complex $L^2(\T)$ and its twofold Hilbert sum. Define
\[
 \Lop(a,b)=Z^{-1}(Pa+Gb)/h,\qquad
 \Lop^*r=(Z\overline P r/h,Z\overline G r/h).
\]
Their norms are bounded by \eqref{eq:uniform}. We need the
estimate with slightly more frequencies at the output and fewer
at the inputs. Put
\[
 w'=w+\lceil\Lambda\rceil,\qquad H'=H+\lceil2\Lambda\rceil,\qquad
 Q'=[-w',w'],\qquad \midd'=[H',n-H'] .
\]

\begin{prop}\label{p:gap}
For all large $n$ there is a uniform $c>0$ such that
\begin{equation}\label{eq:gap}
 \|\Pi_{\midd'}\Lop^*r\|_2\ge c\|r\|_2\qquad
       (\Pi_{Q'} r=r),
\end{equation}
where the input projection acts on both components. The constant
can depend on the fixed choices for the budget.
\end{prop}

\begin{proof}
Suppose otherwise and take a sequence of unit vectors $r$ with
left side tending to zero. The proof has three steps.

\subsection*{Step 1. Restriction to the frequency edges}
Fix $0<d<.02$ and let $T_0$ be any unit vector supported on
$[-w+dn,w-dn]$ in frequency. Define
\begin{equation}\label{eq:derivative}
 x_1=A\pi_+(T_0/F),\qquad x_2=B\pi_-(T_0/F).
\end{equation}
These have bounded $L^2$ norms and $B x_1+A x_2=T_0$. Also
\[
 x_1=T_0/B-A\pi_-(T_0/F).
\]
In particular $x_1$ is a polynomial with frequencies between zero
and $.60n$, and $x_2$ satisfies the reflected assertion. By
\eqref{eq:AB} and Cauchy--Schwarz
\[
 \|x_1-\pi_+T_0\|_{\cf}+\|x_2-\pi_-T_0\|_{\cf}
 \lesssim n^{-1/2}.
\]
For example expand $x_1-\pi_+T_0$ as
$(A-1)\pi_+(T_0/F)+\pi_+((1/F-1)T_0)$.

There is a higher-frequency part of $x_1$ needing the same
angular restriction as $A_f$. Define it by multiplying the
coefficients of $-A_f\pi_-(T_0/F)$ by $\beta(k/n)$ from
Section~\ref{s:target}. This part agrees with $x_1$ above $w$,
since all other factors in the expression for $x_1$ there
are bounded above in frequency by $w$. Its coefficients have
$j$th step-two differences $O_j(n^{-1/2-j})$, by Cauchy--Schwarz
in the convolution using \eqref{eq:far}. Consequently its absolute
value is $O_j(\sqrt n(1+n d_0(x))^{-j})$. After its removal the
remaining frequencies of $x_1$ above $w-dn$ have $L^2$ norm
$O(\sqrt d)+o(1)$. The corresponding statements for $x_2$ hold
on reversing the axis.

Test the adjoint with the input pair
\[
 W\big((1-\theta)x_1+\theta x_2\big),\qquad
 W'\big(\theta x_1+(1-\theta)x_2\big).
\]
Before input projection its image under $\Lop$ differs from $T_0$
by $o(1)$ in $L^2$. Indeed by \eqref{eq:uniform} it suffices to
use $W U_\theta,W' V_\theta$ in the normalized pair. The extra
term is $2\theta(1-\theta)(A-B)(x_1-x_2)$, with
$\sup_{\mathcal T}|A-B|=O(N^{-1/2})$ by \eqref{eq:layer}.

Projection to $\midd'$ costs at most $O(\sqrt d)+o_d(1)$ in
$L^2$. For the higher-frequency parts use their localization near
$0,1/2$ and the same fixed separation as in \eqref{eq:lost}.
For the pieces of width $dn$ adjacent to the two edges use the
$O(\sqrt d)+o(1)$ bounds just proved. All remaining shifts have a
fixed speed margin depending on $d$, since the masks cross over only
where $|v_s-1/2|=O(\Lambda/N)=o(1)$. The corresponding $\ell^1$
tail of the multiplier tends to zero by \eqref{eq:ibp} and its
mask version. These arguments are uniform in $T_0$.
Testing against $r$ now gives
\[
 \|\Pi_{[-w+dn,w-dn]} r\|_2\lesssim\sqrt d+o_d(1).
\]
Letting $d$ tend slowly to zero, we may replace $r$ up to an
$o(1)$ error by a vector supported on $o(n)$ frequencies adjacent
to the edges of $Q'$. For this vector $\|r\|_\infty=o(\sqrt n)$.
By \eqref{eq:AB}, \eqref{eq:uniform} we get
\begin{equation}\label{eq:lostadj}
 \|\Pi_{\midd'}Wr\|_2+\|\Pi_{\midd'}W'r\|_2=o(1).
\end{equation}
Here one uses the $L^\infty$ errors in \eqref{eq:uniform} first,
and then multiplies the $O(n^{-1/2})$ errors in the $L^2$ bounds
for $U_\theta-1,V_\theta-1$ by $\|r\|_\infty$.

\subsection*{Step 2. Concentration at the angular crossings}
The two edge pieces in \eqref{eq:lostadj} are separated in
frequency after multiplication by either wave, up to $o(1)$
in $L^2$. In fact their centers differ by $n+o(n)$ and both
carriers have $o(1)$ coefficient $\ell^1$ tails off a common
$[c_1 n,(1-c_1)n]$ with $c_1>0$. Choose an edge with norm bounded
below along a subsequence. We can use the upper edge, since
complex conjugation of $r$ interchanges the two quantities in
\eqref{eq:lostadj} after the reflection $u\mapsto Z\bar u$.
Shift that edge down by $w'$ and normalize to obtain $f_0$ with
$\|f_0\|_2=1$ and frequencies in $[-o(n),0]$. Put
\[
 T_1=z^{w'-n+H'}W,\qquad T_2=z^{w'-n+H'}W',
 \qquad m_*=2w'-n+2H'=o(N).
\]
The part below $H'$ before shifting the output is negligible by
the same speed margin. Hence
\begin{equation}\label{eq:hardy}
 \|\Pi_{\le0}T_1f_0\|_2+\|\Pi_{\le0}T_2f_0\|_2=o(1),
 \qquad T_1 T_2=z^{m_*}.
\end{equation}

Take a nonnegative smooth cutoff $\alpha$ on the low side equal to
one at distances at least $2C/N$ from the crossing set, and zero
on the high side and at distances at most $C/N$ from the set.
Use a fixed rescaled transition. Since $T_1$ has modulus one,
\begin{equation}\label{eq:hankel}
 \int\alpha |f_0|^2
 \le\|\Pi_{>0}\,\mathsf M_{\alpha T_1}\Pi_{\le0}\|_{\op}+o(1),
\end{equation}
where $\mathsf M$ denotes multiplication. This follows by pairing
$\alpha T_1 f_0$ with $T_1 f_0$ and using \eqref{eq:hardy}.
The squared Hilbert--Schmidt norm on the right is
$\sum_{k>0} k|\widehat{\alpha T_1}(k)|^2$ by counting pairs of
indices. It tends to zero in the successive limits $n\to\infty$
and $C\to\infty$. Indeed outside the linear crossing cores,
use the fixed bound and \eqref{eq:ibp}, giving a total
$O(n^{-2}+(\Lambda/n)^2)$ there. On the cores use
\eqref{eq:away} since $w'-n/2+H'=o(N)$. For example the sum
of $k N^{-2}(C+k/N)^{-6}$ is $O(C^{-4})$.
Use $T_2$ on the high side. It follows that for some fixed large
$C$, after taking a subsequence one of the finitely many centers
$\xi$ satisfies
\begin{equation}\label{eq:nonzero}
 \int_{|x-\xi|\le 2C/N}|f_0(x)|^2\dx\ge c_2>0 .
\end{equation}

\subsection*{Step 3. The square on the enlarged scale}
Write $u_n(y)=N^{-1/2} f_0(\xi+y/N)$ in this step.
These functions are precompact in $L^2$ on each fixed compact
interval. To prove this, take $\varphi\in C_c^\infty(\R)$ and
$\varphi_N(x)=\varphi(N(x-\xi))$ using the local representative.
In $\varphi_N f_0$ the frequencies above $A_*N$ have $L^2$ norm
$O_\varphi(1/A_*)$ by the one-sided support of $f_0$ and the
Fourier $\ell^1$ tail of the cutoff. For frequencies below $-A_*N$
use $(\varphi_N\overline T_1)(T_1 f_0)$ and \eqref{eq:hardy}.
The cutoff times $\overline T_1$, in the $y$ variable, has uniformly
bounded smooth norms. In fact $\Lambda/N\to0$, so this is the
linear core of \eqref{eq:crossing}, with a bounded quadratic
coefficient and residual slope $o(1)$ after the shift. Thus the
negative tail has $L^2$ norm $O_\varphi(1/A_*)+o(1)$.
After truncating to $[-A_*N,A_*N]$ and rescaling with $N^{-1/2}$,
the functions and their first derivatives on the line are uniformly
bounded for each $A_*$ by Cauchy--Schwarz. This proves the claimed
compactness by first fixing $A_*$ and then letting it tend to infinity.

Pass to a locally strong limit $b$. It is nonzero by
\eqref{eq:nonzero}. Yet $f_0^2$ has only nonpositive frequencies,
each coefficient bounded by one, and $z^{m_*} f_0^2$ differs by
$o(1)$ in $L^1$ from a function with strictly positive frequencies,
by multiplying the positive parts in \eqref{eq:hardy}.
Thus outside at most $\max(m_*,0)=o(N)$ indices all coefficients
of $f_0^2$ are uniformly $o(1)$. Since
$\|\varphi_N\|_{\Wien}=O_\varphi(1)$ and
$\|\varphi_N\|_{\cf}=O_\varphi(1/N)$, we obtain
\[
 \int_{\R} u_n(y)^2\varphi(y)\dif y
   =\int_{\T} f_0(x)^2\varphi_N(x)\dx\longrightarrow0 .
\]
Local strong convergence gives $b^2=0$, a contradiction.
This proves Proposition~\ref{p:gap}.
\end{proof}

\section{A filtered inverse with two localization properties}\label{s:filter}

Use a real frequency multiplier $S$ with values in $[0,1]$ supported
in $\midd$, symmetric about $n/2$, and equal to one on $\midd'$.
Use an even real multiplier $\chi$ supported in $Q'$, equal to one
on $Q$, also between zero and one. Both have first differences
$O(1/\Lambda)$, for instance by linear interpolation. We let $S$
act on both inputs. On the full output space put
\begin{equation}\label{eq:normal}
 A_*=\Lop S^2\Lop^*,\qquad
 \Aop=\chi A_*\chi+1-\chi^2,\qquad
 \Bop=S^2\Lop^*\chi\Aop^{-1}.
\end{equation}
By Proposition~\ref{p:gap},
\[
 \langle\Aop x,x\rangle
  =\|S\Lop^*\chi x\|_2^2+\|x\|_2^2-\|\chi x\|_2^2
  \ge\min(c^2,1)\|x\|_2^2.
\]
All operators in \eqref{eq:normal} are uniformly bounded and
$\Aop$ is the identity outside a finite block. Also
\begin{equation}\label{eq:core}
 \Pi_Q\Lop\Bop=\Pi_Q,\qquad
 \suppf(\Bop x)_i\subset\midd\quad(i=1,2),
\end{equation}
where $\suppf$ denotes Fourier support. The first equality follows
on applying $\Pi_Q$ to $\Aop\Aop^{-1}=1$.

\subsection{Angular weights}
Both $\Bop$ and $\Lop\Bop$ act boundedly for the norms
\eqref{eq:weight}, uniformly over all centers and $n$. Indeed
the commutators of $S,\chi$ with multiplication by $z$ have
operator norm $O(1/\Lambda)$. The multiplication operators
$\Lop,\Lop^*$ commute with this shift. Use the product rule
and the identity
\[
 [z,\Aop^{-1}]=-\Aop^{-1}[z,\Aop]\Aop^{-1}
\]
to obtain the same commutator bound for the two operators.
This proves the weighted assertion, using the sum of the norms
on the two inputs. Working on the whole output space avoids a
sharp cutoff through a localized error.

\subsection{Remote coefficients}
We claim that $\Lop\Bop$ takes any bounded $L^2$ sequence with
vanishing remote coefficients to one of the same kind.
Call a family of uniformly bounded operators $T_n$ column tight if
\begin{equation}\label{eq:column}
 \lim_{R_0\to\infty}\limsup_{n\to\infty}\sup_{k\in\Z}
 \|\Pi_{\{|j-k|>R_0\}} T_n z^k\|_2=0 .
\end{equation}
These families are closed under addition, composition and uniform
operator norm limits. For composition, first approximate the right
column by a fixed number of entries near $k$, then truncate the
columns of the left operator about each of these entries. This
gives the assertion by Cauchy--Schwarz and the uniform norm bounds.

The key example is $A_*$. Only $|k|\le n$ matters, since the
two polynomials have frequencies in $[0,n]$ and $S$ is supported
in that interval. Given a sequence of such $k$ take a subsequence
along which $k/n\to\alpha$, the grid speed parameter converges and
all centers converge. The speeds $v_s$ converge off finitely many
joins and limiting crossing centers to a piecewise strictly monotone
function $v_\infty$. This follows from the finite geometry and
\eqref{eq:crossing}, passing also to limits of all segment ends.
Then
\begin{equation}\label{eq:transport}
 S^2(Wz^k)=Wz^k\,\ind_{\{0<v_\infty+\alpha<1\}}
                    +o_{L^2}(1).
\end{equation}
Indeed the equality sets at zero or one have measure zero.
Off arbitrarily small neighborhoods of the joins and the equality
sets use a smooth partition. On each part the speeds are separated
from the thresholds and are eventually on the stated side. The
ordinary nonstationary estimate applies, since outside the shrinking
crossing regions the smooth estimates are uniform on these compact
pieces. The remaining angular set costs arbitrarily little in
$L^2$ since the wave has modulus one. The same statement holds
for $W'$ with speed $1-v_\infty$.

In \eqref{eq:transport} replace $W,W'$ by $Z\overline P/h$ and
$Z\overline G/h$, respectively. This costs $o(1)$ in $L^2$ by
\eqref{eq:uniform} and \eqref{eq:AB}. After applying the conjugate
multipliers on the left in $A_*$ the errors remain $o(1)$ since
the multipliers are uniformly bounded. Therefore $z^{-k}A_*z^k$
converges in $L^2$ along this subsequence to the sum of the two
indicators. This proves \eqref{eq:column} for $A_*$ by contradiction.

Now $\Aop^{-1}$ is approximable in operator norm by polynomials
in $\Aop$, uniformly by the two-sided spectral bounds, for
example by a geometric series with a fixed sufficiently small step.
Consequently $(\Lop\Bop)^*=\Aop^{-1}\chi A_*$ is column tight.
To test a remote coefficient of $\Lop\Bop v$, truncate the
corresponding adjoint column about its index. The remainder has
arbitrarily small pairing with bounded $v$, and the finite part
sees only remote coefficients of $v$. Its $\ell^1$ norm is bounded
by a constant depending on the chosen truncation. This proves the claim.

\section{Exact correction}\label{s:solve}

Define
\[
 v_0=-\Pi_Q M_0,\qquad v_\xi=-M_\xi,\qquad
 v=v_0+\sum_\xi v_\xi .
\]
Then $\|v\|_2\le C(1+\sqrt n\,\Lambda/n)=o(\sqrt n)$ and
$\Pi_Q v=-\Pi_Q M$. Solve on the full output space
\begin{equation}\label{eq:iteration}
 u=v-h^{-2}Z^{-1}(\Bop u)_1(\Bop u)_2 .
\end{equation}
For any $x$ we have
$\|(\Bop x)_i\|_\infty\lesssim\sqrt n\|x\|_2$
by the input support and Cauchy--Schwarz. Thus on the ball of
radius $4C(1+\sqrt n\,\Lambda/n)$ the quadratic term has
Lipschitz constant $o(1)$ in $L^2$. The map preserves that ball
for large $n$ and iteration from zero converges to the unique
solution there. In particular $\|u\|_2=o(\sqrt n)$.

Replace the pair in \eqref{eq:pair} by
\[
 G_1=G+h^{-1}(\Bop u)_1,\qquad P_1=P+h^{-1}(\Bop u)_2 .
\]
The input changes have $L^2$ norm $o(1)$, so admissibility follows
from the strict interior margin and the fixed ends are unchanged.
By \eqref{eq:core} and \eqref{eq:iteration},
\begin{equation}\label{eq:last}
 Z^{-1}(G_1P_1-E)-h^2-R
  =J_1+M+\Lop\Bop u+h^{-2}Z^{-1}(\Bop u)_1(\Bop u)_2
\end{equation}
vanishes on $Q$ in frequency. The last term has coefficient norm
$O(\|u\|_2^2/n)=o(1)$. It remains to check $\Lop\Bop u$ outside $Q$.
A bound on its $L^2$ norm by $o(\sqrt n)$ would be insufficient.

Freeze one factor at the solution and put
\[
 K_0x=-h^{-2}Z^{-1}(\Bop u)_1(\Bop x)_2 .
\]
Its operator norm is $o(1)$ in $L^2$ and in every norm
\eqref{eq:weight}, since $\Bop$ is bounded in these norms and
$\|(\Bop u)_1\|_\infty=o(n)$. Hence
\[
 u=(1-K_0)^{-1}v_0+\sum_\xi(1-K_0)^{-1}v_\xi .
\]
The first term is $v_0+o_{L^2}(1)$, so its image under $\Lop\Bop$
has vanishing remote coefficients. For every other term, by
\eqref{eq:M} and the angular weights,
\[
 \|\Lop\Bop (1-K_0)^{-1}v_\xi\|_{\cf}
 \lesssim\Lambda^{-1/2}\|v_\xi\|_{(\xi)}
 \lesssim\sqrt{\Lambda/n}=o(1).
\]
There are only a fixed number of crossings. Substituting in
\eqref{eq:last} gives the required exterior bound $C\varepsilon+o(1)$.

All final polynomials have real coefficients. Indeed the construction
and the iteration preserve $f(x)=\overline{f(-x)}$. In the symmetric
case $U=D$, $V=C$, $R^*=R$ the initial pair satisfies $P=Z\bar G$.
This follows directly from $Y=Z\bar X$, the symmetric cuts, and
$V_\theta=\overline{U_\theta}$. The input involution
$(a,b)\mapsto(Z\bar b,Z\bar a)$ intertwines $\Lop$ with complex
conjugation on the output. The same property for the adjoint and
the symmetry of $S,\chi$ give the corresponding relation for
$\Bop$. The two sums in the convention after \eqref{eq:M} preserve
the symmetry, so $v$ is real-valued in the symmetric case.
Iteration from zero now gives $P_1=Z\overline{G_1}$.

For each fixed budget all the thresholds can be taken uniformly
in the data. In particular, failure of uniformity in the adjoint
bound or the column estimate would provide exactly the sequences
used in their proofs. Take a sequence of decreasing budgets, choose
$\gamma<1$ tending to one as in Lemma~\ref{l:repair}, and increase
the starting length at each stage. This proves
Theorem~\ref{t:joint} and completes the proof of Theorem~\ref{t:ac}.

\section{Scope}

The width statement allows any preassigned sublinear excess over
one half. The convergence rates of the energy and the exterior
tolerance can depend on this choice. The elementary obstruction
in Section~1 already couples those rates for constant negative
data. The proof does not prescribe the complete autocorrelation,
and it gives no uniform positive excess proportion for symmetric
data.

The accompanying \href{https://github.com/AxelHu/lean-formalizations/tree/31222ab6c3c13ea4542ad1acd637ce486f484194/seeded-products}{Lean files} verify \href{https://github.com/AxelHu/lean-formalizations/blob/31222ab6c3c13ea4542ad1acd637ce486f484194/seeded-products/Lean/SeededProductsStatement.lean}{selected parts of the argument}.
They include the finite obstruction from aperiodic lags, common
selection for an ellipsoid from the pairwise Gram estimates, the
shifted square test on integer frequencies, localization under a
commutator bound, and exact polynomial corrections subject to
the indicated linear estimates. The angular construction, the
crossing estimates, compactness and the full asymptotic theorems
are proved on paper.

\phantomsection
\end{document}